\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Crossing overlap and the resistance exponent in critical planar percolation},
pdfauthor={Yan Ru Pei},
pdfkeywords={critical percolation, effective resistance, crossing paths, extremal length, spectral dimension}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Crossing overlap and the resistance exponent\\ in critical planar percolation}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25768608}{\nolinkurl{https://doi.org/10.5281/zenodo.25768608}}}
\date{December 29, 2026\releaseDOI}
\begin{document}
\maketitle

\begin{abstract}
How much must two independent crossings of the same percolation sample overlap?
Consider critical site percolation on the triangular lattice, conditioned on a horizontal crossing of a rhombus.
Take any subsequential limit in distribution of the family of compact crossing traces, using Hausdorff distance twice.
Assume the resistance estimates of {\DJ}ankovi\'c, Markering, Miller and Yuan specified in Section 2.
Almost surely, the minimum expected number of closed squares hit by both traces in an \(m\) by \(m\) grid is \(m^{\beta+o(1)}\), where \(\beta\) is the resistance exponent.
The minimum is over sampling laws on the realized family.
One law achieves this exponent at all integer resolutions, even for the conditional expectation given almost any first trace.
We project electrical current onto coarse grids and route arbitrary crossing laws back through local open components.
The resulting test for the Alexander--Orbach prediction leaves the value of \(\beta\) unresolved.
\end{abstract}

\section{Overlap of two crossings}

In a finite connected network of unit resistors, the effective resistance between two terminals equals the minimum expected number of edges shared by two independent paths drawn from the same law \cite[Theorem~5.1]{AP}.
The underlying random-path and extremal-length descriptions appear in Lyons and Peres \cite[Section~2.5 and Exercise~2.78]{LP}, who also give the common-edge formulation for paths to infinity in transient networks \cite[Exercise~3.2]{LP}.
How much of this information survives if one records only the squares visited by a path?
In critical percolation a square may contain several disjoint routes.
Two traces can meet the same square without sharing a single edge, and a trace can return to the square many times.
We show, under the resistance hypotheses in Section~\ref{sec:inputs}, that the growth exponent survives even if one first passes to a continuum family of traces.

Use triangular coordinates, with steps
\(\pm(1,0),\pm(0,1),\pm(1,-1)\), and the maximum norm on coordinates.
A coordinate square is a rhombus in the usual triangular embedding.
Sites are independently open with probability \(1/2\).
For \(n\ge2\) put \(N=n-1\) and \(\Lambda_n=[0,N]^2\cap\Z^2\).
Condition on the event \(A_n\) of an open left-to-right crossing in \(\Lambda_n\).
A crossing starts on column \(0\) and ends on column \(N\).

Let \(\mathcal C_n\) be the family of traces of all simple open crossings.
We interpolate edges linearly, divide coordinates by \(N\), and keep the compact image of each path in \(I=[0,1]^2\).
Write \(\mathcal K(X)\) for the nonempty compact subsets of a compact metric space \(X\), with Hausdorff distance.
Both \(\mathcal K(I)\) and \(\mathcal K(\mathcal K(I))\) are compact.
Take \(\mathcal C\) with any weak subsequential limit law of \(\mathcal C_n\) in the latter space under the conditioning.
Every member of \(\mathcal C\) is connected and meets both vertical sides, since these properties are closed under Hausdorff convergence.
For limits of percolation path systems with control of parametrizations, see Aizenman and Burchard \cite[Theorems~1.2 and~A.1]{AB}.
DMMY discuss the relation with cluster path metrics after Proposition~3.1 in \cite{DMMY}.
The argument here requires no identification of \(\mathcal C\) with a particular space of continuum paths.

Write \(\mathcal G_m\) for the \(m^2\) closed squares of side \(1/m\) in the regular grid on \(I\).
We count each square at most once for a given trace, including every square touched on its boundary, as in the finite-cover definition of length in \cite[Section~5.1]{PT}.
For a compact family \(\mathcal A\), let \(\mathcal P(\mathcal A)\) denote its Borel probability measures.
For \(\mu\in\mathcal P(\mathcal A)\) define
\begin{align*}
 h_B(\mu)&=\mu\{K:K\cap B\ne\varnothing\},\\
 H_m(K,\mu)&=\sum_{B\in\mathcal G_m:\,K\cap B\ne\varnothing} h_B(\mu),\\
 Q_m(\mu)&=\int H_m(K,\mu)\,d\mu(K)=\sum_{B\in\mathcal G_m}h_B(\mu)^2,
 \qquad W_m(\mathcal A)=\min_{\mu\in\mathcal P(\mathcal A)}Q_m(\mu).
\end{align*}
Thus \(H_m\) is the expected number of common squares given the first trace, and \(Q_m\) averages over both independent draws from \(\mu\).
The law can be chosen after seeing the whole family.
At fixed \(m\) only finitely many hit vectors occur, and their convex hull is exactly the set of possible vectors \((h_B(\mu))_B\).
This gives the minimum in \(W_m\).

\begin{theorem}\label{thm:main}
Assume the resistance hypotheses of Section~\ref{sec:inputs} from
{\DJ}ankovi\'c, Markering, Miller and Yuan \cite{DMMY}, with exponent \(\beta\).
For any limit law above, almost surely in \(\mathcal C\) there exists a single
\(\mu_*\in\mathcal P(\mathcal C)\) such that, as \(m\) tends to infinity through the integers,
\begin{equation}\label{eq:main}
 W_m(\mathcal C)=m^{\beta+o(1)}
 \quad\text{and}\quad Q_m(\mu_*)=m^{\beta+o(1)} .
\end{equation}
On the same event, for every \(\mu\in\mathcal P(\mathcal C)\),
\begin{equation}\label{eq:pointwise}
 \liminf_{m\to\infty}\frac{\log H_m(K,\mu)}{\log m}\ge\beta
 \qquad\text{for \(\mu\)-almost every \(K\)}.
\end{equation}
For \(\mu_*\) the limit exists and equals \(\beta\) almost everywhere.
The intersection of two independent \(\mu_*\)-samples, when nonempty, almost surely has upper box dimension at most \(\beta\).
\end{theorem}

The law \(\mu_*\) attains an exponent. It need not minimize each finite problem.
In \eqref{eq:pointwise} the exceptional set of traces may depend on \(\mu\).

The motivation comes from Physics Commons
\href{https://openrsi.foundation/openrsi-physics/\#commons/p/PC-008525}{PC-008525} \cite{PC}.
It asks whether the spectral dimension \(d_s\) of the incipient infinite cluster equals \(4/3\) and seeks its exact value.
Under the additional return probability formula in \cite[Corollary~1.4]{DMMY},
the strict inequality \(d_s<4/3\) is equivalent to \(\beta>91/96\).
Section~\ref{sec:dual} gives a test using nonnegative weights on squares.
The comparison with this threshold remains open here.

\paragraph{Related results.}
Albin and Poggi-Corradini \cite[Theorem~5.1]{AP} express reciprocal discrete \(2\)-modulus as minimum expected overlap.
Albin, Lind and Poggi-Corradini \cite[Theorems~2 and~4]{ALP} treat orthodiagonal approximations of analytic quadrilaterals with canonical weights.
Their optimal measures on distinguished noncrossing path families converge to the transverse measure on extremal curves, and their discrete moduli converge to the continuum modulus.
For conformal loop ensemble gaskets, Miller and Yuan \cite[Section~3.3.1]{MY} use a graph built from sampled points and metric data to approximate resistance.

In an earlier contribution to PC-008525, Jacob Damb\"ock \cite{JD} proposes \(3/4<\beta<\chi\), where \(\chi\) is the chemical distance exponent.
His estimates in \cite[\texttt{moments.md}, (8)]{JD} concern moments of edge currents and disorder averages of minimum flow costs on the lattice.
We use ideas from that contribution in Sections~\ref{sec:cuts} and~\ref{sec:projection}, independently of the proposed bounds.
Our comparison concerns a second geometric scale.
We send the lattice spacing to zero at fixed grid resolution and then refine the grid, using only Euclidean hits of the limiting traces.

\paragraph{The comparison.}
At lattice scale \(n\) we decompose one electrical current into crossing paths.
Around every possible starting site in each grid square we find an annulus whose crossing costs a definite amount of energy on the local resistance scale, up to a small power loss.
This yields the upper estimate for the same law at every resolution.
For the reverse estimate we lift an arbitrary law to a flow.
We remember which local component each visit uses, erase repetitions of these labels, and connect successive transitions in enlarged squares.
A lower bound on resistance in an enlarged domain pays for the extra room near the boundary.
After taking the limit, a separate geometric argument compares grids even when the resolution is chosen as a function of the first trace.

\section{Resistance hypotheses and conventions}\label{sec:inputs}

Each edge between neighboring open sites has conductance one.
We take all internal edges of the indicated domain.
To measure resistance between two sets of sites we wire each set separately, using only open sites there.
Disconnected terminals have infinite resistance.
Write \(S_n\) for the resistance between the two vertical sides of \(\Lambda_n\).

We state the precise hypotheses we take from the preprint of {\DJ}ankovi\'c, Markering, Miller and Yuan (DMMY) \cite{DMMY}.
They apply with a common deterministic resistance normalization \(q_s>0\) for a square of \(s\) sites per side and an exponent \(\beta>0\).
We use their resistance units before spatial rescaling.
Their coordinates on \(\Lambda_s\) divide by \(s\), while our crossing traces divide by \(s-1\).
The difference tends to zero uniformly.
The linear map to the equilateral lattice sends the coordinate basis to \((1,0)\) and \((1/2,\sqrt{3}/2)\), so distances differ from coordinate distances by bounded factors.

\paragraph{Compactness with spatial projection.}
Rank clusters of both colors together in decreasing order of diameter in the equilateral embedding.
For each fixed rank, the compact cluster with its internal resistance metric divided by \(q_s\) and its spatial projection converges in distribution to a compact metric space with a continuous spatial projection.
Here for a closed cluster we use unit conductances on its own edges.
We use the resistance part of \cite[Theorem~1.1]{DMMY}, forgetting the measure.
The function topology in \cite[Section~2.2, (2.4) and (2.6)]{DMMY} gives correspondences with vanishing metric distortion and vanishing spatial errors along a convergent sequence.
Indeed one pairs points close in a common embedding whose projections are also close.

\paragraph{Crossing resistance.}
The variables \(U_n=S_n/q_n\) are tight given \(A_n\).
This follows from the conditional mean bound in \cite[Corollary~1.2]{DMMY}, which compares that mean and each fixed conditional crossing quantile to \(q_n\).
The normalization itself is the fixed high quantile of an auxiliary conditional two-point distance in \cite[Section~3.2.1, (3.4)--(3.5), and Section~3.2.4]{DMMY}.

\paragraph{Scale comparison.}
We assume, for every sufficiently small \(\delta>0\) and all sufficiently large integers \(b\ge a\),
\begin{equation}\label{eq:ratio}
 c_\delta(b/a)^{\beta-\delta}
 \le q_b/q_a \le C_\delta(b/a)^{\beta+\delta}.
\end{equation}
Here and below positive constants denoted by \(c,C\), possibly subscripted, can change between occurrences.
To see which estimates give \eqref{eq:ratio}, fix an allowed integer \(R>1\).
Equation (10.1) of \cite{DMMY} puts \(q_{Rs}/q_s\) between \(R^{\beta-\delta}\) and \(R^{\beta+\delta}\) for all sufficiently large \(s\).
The comparisons following it \cite[pp.~124--125]{DMMY} give
\(c_R q_{R^{j-1}}\le q_s\le C_R q_{R^j}\) when \(R^{j-1}<s\le R^j\).
Thus \(q_s\) is comparable to \(q_{R^j}\) with constants independent of \(j\).
If \(a,b\) correspond to \(i,j\), respectively, multiply the one-step bounds from \(i\) to \(j\) and use
\(R^{-1}b/a\le R^{j-i}\le Rb/a\).
The two endpoint comparisons cost only constant factors.
In particular \(q_s\to\infty\).
Knowing only \(q_s=s^{\beta+o(1)}\) would leave uncontrolled errors when both sizes tend to infinity at a fixed ratio.

\paragraph{Interior resistance.}
Fix a positive relative margin and \(A>0\).
In a square of \(s\) sites per side, with probability at least \(1-C_A t^{-A}\), every pair connected by an open path staying at least this margin from the sides in unit coordinates has resistance in the square at most \(C_A t q_s\).
Here \(s,t\) are sufficiently large and constants may also depend on the margin.
The estimate is simultaneous over paths.
In \cite[Proposition~7.1, (7.2)]{DMMY} the additional term in the threshold is
\(\operatorname{dist}(\gamma,\partial\Lambda_s)^{-1/4-\nu}\) for fixed \(\nu>0\), which is bounded here.
The distance is in rescaled space.

The common choice of \(q_s\) in these hypotheses matters.
DMMY choose their quantile parameter in Section~3.2.4 for H\"older exponent \(1/4\).
In their proof of Proposition~7.1 on p.~106 the auxiliary choice \(\nu=1/32\) gives \(5/8-12\nu=1/4\), and the boundary power \(1/4+3\nu\) there is harmless at fixed margin.
One can also compare a different fixed high quantile used in (7.2) to this normalization using their Lemma~5.1 and (7.1).
Indeed, let \(e>0\) bound below the probability of their conditioning event \(E(\Lambda_s)\) for all large \(s\).
On this event the auxiliary distance is between connected sites.
For a fixed tail parameter \(0<p'\le1/2\), use (7.1) with error less than \(ep'\).
The path diameter in unit coordinates is bounded, so the conditional probability that the auxiliary distance exceeds \(C_{p'}q_s\) is below \(p'\).
Thus the \((1-p')\)-quantile in (3.4) is at most \(C_{p'}q_s\), the direction needed for the interior upper bound.
All these comparisons concern fixed parameters.

\paragraph{Percolation estimates.}
Use the full independent configuration, extending it outside \(\Lambda_n\).
Russo--Seymour--Welsh (RSW) bounds give \(\inf_n\mathbb P(A_n)>0\).
For a fixed-ratio annulus or a strip of bounded aspect ratio, a specified traversal has probability at most \(\rho<1\) uniformly at large scales.
Indeed a closed circuit or transverse crossing blocks it, with probability bounded below by RSW and positive association.
By the van den Berg--Kesten (BK) inequality, the probability of \(j\) vertex-disjoint open traversals is at most \(\rho^j\).
See \cite[pp.~10--12, Theorem~2]{Nol} for these inequalities on the triangular lattice.
The same estimates hold with colors exchanged.
By the vertex form of Menger's theorem \cite[Theorem~3.3.1]{Die}, the minimum number of open sites meeting every open traversal equals the maximum number of vertex-disjoint traversals.
Cuts may include terminal sites.
We use independence and BK before conditioning.
The probability of any exceptional event increases by at most \(1/\mathbb P(A_n)\) on conditioning.

\paragraph{Flows.}
An edge vector has one signed coordinate per unoriented edge, relative to any fixed orientation.
Its energy is its squared \(\ell^2\) norm.
By Thomson's principle \cite[Section~2.4]{LP}, routing a mass \(a\) between two wired sets costs at least \(a^2\) times their resistance.
Indeed the electrical flow of that mass is a potential gradient orthogonal to its difference from any competing flow, by summation by parts on the wired graph.
For unit mass its energy equals the voltage drop.
Orient its nonzero edges down the potential.
Repeatedly following a source-to-sink path and subtracting the minimum current on that path decomposes it into a probability law on simple paths, since the orientation is acyclic.
Each edge has traversal probability equal to the absolute current.
The paths lift to the unwired graph with their actual endpoints.
Conversely, averaging any law on simple crossing paths gives a signed unit flow whose absolute edge currents are bounded by the edge traversal probabilities \cite[(2.17)--(2.18)]{LP}.
Thus at lattice resolution the minimum expected number of shared edges is exactly the resistance.
This equality gives no uniform estimate for visits to boxes containing arbitrarily many lattice edges.

\section{Lower bounds from two separated cuts}\label{sec:cuts}

For \(z\in\Z^2\), let \(B(z,s)\) be the coordinate square of radius \(s\) about \(z\).
Let \(R(z,s)\) be the resistance in the induced annulus
\(s\le\|x-z\|_\infty\le4s\) between its two boundary layers.
Also set
\[
 \widehat\Lambda_n=[-N,2N]^2\cap\Z^2 .
\]
Within this larger square measure resistance between the original two side segments \(\{0\}\times[0,N]\) and \(\{N\}\times[0,N]\), wiring each separately.
Let \(T_n\) be this resistance divided by \(q_n\).
On \(A_n\), \(0<T_n\le U_n\).
The enlargement in \cite[proof of Corollary~1.2, p.~123]{DMMY} extends only past the electrodes.
Here we extend in both directions.
We need the lower bound even though current can pass above and below the original square.

\begin{lemma}\label{lem:cuts}
Under the compactness and scale hypotheses of Section~\ref{sec:inputs}, for every \(p>0\) there is \(d_p>0\) such that for all sufficiently large \(s\) and all \(z\),
\begin{equation}\label{eq:annulus}
 \mathbb P\{R(z,s)<d_p q_s\}\le p .
\end{equation}
Moreover \(T_n\) is bounded away from zero in probability given \(A_n\).
\end{lemma}

\begin{proof}
We adapt the cut arguments of \cite[proofs of Corollaries~1.2 and~1.3, pp.~124--126]{DMMY}.
In particular we use the rank argument and restriction of current to an ordered pair of cut sites from Damb\"ock \cite[\texttt{current.md}, Sections~1 and~3]{JD}.

First fix \(a>0\).
In a square of side comparable to \(s\), except with arbitrarily small probability, every connected pair of open sites at distance at least \(as\) has resistance in that square at least \(c q_s\).
Here \(c>0\) may depend on \(a\), the size comparison and the error allowed.
To prove this, the number of clusters of diameter at least a fixed positive multiple of \(s\) is tight.
Indeed, cover the square by a net of mesh much smaller than that multiple times \(s\).
A cluster of the required diameter has a point near a net point and a second point far enough away to force a traversal of a fixed-ratio annulus about that net point.
The net size is bounded independently of \(s\).
Distinct clusters of one color yield disjoint traversals, so BK gives the assertion by summing over the net and the two colors.
For annuli extending outside the square we may count traversals in the full configuration.

It now suffices to consider a fixed finite number of ranks, since the two spatial norms are equivalent.
Fix a positive lower bound on the normalized spatial separation.
For each rank and each \(u>0\), the event that two points have at least this separation and rescaled resistance at most \(u\) is closed in the function topology.
Indeed, in a converging sequence take partners of the two points in the limiting space under correspondences of vanishing errors.
Compactness gives a subsequential pair of limits satisfying both weak inequalities.
In the limiting space the probability of this event tends to zero as \(u\downarrow0\), by uniform continuity of the projection.
The closed-set bound for weak convergence therefore makes the failure probability arbitrarily small for all large sizes by choosing \(u\) small enough.
Use a finite union bound and \eqref{eq:ratio} to finish the pair estimate.
The projection need only be continuous.

For \eqref{eq:annulus}, choose cuts in the two subannuli of radii
\([s,3s/2]\) and \([3s,4s]\), rounding inward to integers.
By BK and Menger, both cuts have size at most \(J\) except with probability as small as desired, for \(J\) fixed sufficiently large.
If a traversal exists, decompose the unit electrical current into paths.
Each path has a traversal of the inner subannulus followed by one of the outer subannulus.
Select a cut site on each in that order.
One pair \(u,v\) is selected by mass at least \(J^{-2}\).
Keep only the segments of those paths from \(u\) to \(v\), with their original weights.
All edge orientations are consistent, so the energy of this flow is at most the original energy.
Viewed as a flow in the full square \(B(z,4s)\), it costs at least \(J^{-4}\) times the resistance there between the actual sites \(u,v\).
Their separation is at least \(s\).
Choose \(J\) first and apply the pair estimate, proving \eqref{eq:annulus}.
We used the full square to bound the probability, while the event on the left of \eqref{eq:annulus} depends only on sites of the annulus.

For \(T_n\) use two strips running the full height of \(\widehat\Lambda_n\), with horizontal intervals
\([N/6,N/3]\) and \([2N/3,5N/6]\), again rounded inward.
Every path between the original terminals traverses these strips in order, possibly with other visits.
Their aspect ratios are bounded.
The same two cuts and the pair estimate in \(\widehat\Lambda_n\) give the desired bound with \(q_{3N+1}\) in place of \(q_n\).
Apply \eqref{eq:ratio} and transfer the exceptional probability to the conditional law.
\end{proof}

\section{Projecting one current onto coarse grids}\label{sec:projection}

Throughout Sections~\ref{sec:projection}--\ref{sec:limit} assume the hypotheses of Section~\ref{sec:inputs}.
Fix \(0<\delta<\min(\beta/2,1/4)\).
All mesh estimates hold for every sufficiently large integer \(m\), then for all sufficiently large \(n\) depending on \(m\) and \(\delta\).
Their constants are independent of \(m,n\).
Put \(r=\lceil N/m\rceil\).
For each \(B\in\mathcal G_m\), choose a lattice point \(z_B\) nearest in coordinate distance to the center of \(NB\), with deterministic ties.

For \(m\ge128\) and \(N\ge2m\) the squares \(B(z_B,8r)\) lie in \(\widehat\Lambda_n\) and have overlap at most \(40^2\).
Indeed the unrounded centers have spacing \(N/m\), each moves by at most \(1/2\) per coordinate, and \(r\le3N/(2m)\).
A trace hitting \(B\) has a path vertex in \(B(z_B,2r)\), allowing one step for an interpolated hit.
At least one endpoint is outside \(B(z_B,8r)\), since the two endpoints are \(N\) apart horizontally.

On \(A_n\) decompose the unit electrical current \(i\) in \(\Lambda_n\) into simple crossing paths and denote the induced law of traces by \(\mu_n\).
Make the choices deterministically on the finite configuration space, independently of \(m\).
The decomposition can be used for all resolutions.
Albin, Lind and Poggi-Corradini \cite[Theorems~1--2]{ALP} obtain a distinguished noncrossing decomposition in their planar setting.
Here any acyclic decomposition suffices, since we use only the absolute edge loads and the existence of a subsequential law.

\begin{lemma}\label{lem:projection}
With conditional probability at least \(1-C_\delta m^{-4}\),
\begin{equation}\label{eq:upper}
 Q_m(\mu_n)\le C_\delta U_n\,m^{\beta+\delta(5+\beta+\delta)} .
\end{equation}
\end{lemma}

\begin{proof}
For a probability law on simple paths let the unsigned load of an edge be the probability of using it in either direction.
We first show that, outside an exceptional event of the stated probability, for every \(B\) every law on simple open paths from \(B(z_B,2r)\) to the exterior of \(B(z_B,8r)\) has loads \(\lambda_e\) satisfying
\begin{equation}\label{eq:local}
 \sum_{e\subset B(z_B,8r)}\lambda_e^2
 \ge c_\delta q_r m^{-\delta(4+\beta+\delta)} .
\end{equation}

We use the independent annuli argument of \cite[proof of Corollary~1.3, pp.~125--126]{DMMY} at enough centers to cover every possible starting site.
Let \(b=\lfloor r/m^\delta\rfloor\).
Cover \(B(z_B,2r)\) by at most \(C m^{2\delta}\) squares \(B(y,b)\) with centers there.
For each center use annuli with inner radii
\(s=8^j b\le r/4\), \(j\ge0\), and outer radii \(4s\).
There are at least \(\delta\log_8 m-C\) of them, with disjoint site sets for that center.
All lie inside \(B(z_B,8r)\).
Choose \(p\in(0,1)\) so small that \(\delta\log_8(1/p)>8+2\delta\).
Call an annulus good if \(R(y,s)\ge d_p q_s\).
By \eqref{eq:annulus} and independence before conditioning, the probability of no good annulus at a fixed center is at most \(p^{\delta\log_8 m-C}\).
Here \(m\) is fixed before \(n\) grows, so even \(b\) can exceed the threshold in \eqref{eq:annulus}.
A union bound over at most \(C m^{2+2\delta}\) centers, counting all boxes, and division by \(\mathbb P(A_n)\) give the required error.

Now let the path law be arbitrary.
Some covering square contains starting mass \(a\ge c m^{-2\delta}\).
Each path in this mass crosses the good annulus at the corresponding center.
Keep one traversal from the inner to the outer layer on each path.
The resulting signed flow has mass \(a\), and its absolute coordinates are bounded by the unsigned loads.
By Thomson's principle its energy is at least \(a^2 d_p q_s\).
Since \(s\ge b\ge r/(2m^\delta)\), \eqref{eq:ratio} gives
\(q_s\ge c_\delta q_r m^{-\delta(\beta+\delta)}\), proving \eqref{eq:local}.

For each \(B\) take the paths of the electrical decomposition whose traces hit \(B\).
Retain a segment from a vertex in \(B(z_B,2r)\) towards an endpoint outside \(B(z_B,8r)\), stopping at first exit.
As in Damb\"ock \cite[\texttt{README.md}, Section~3]{JD}, we can reverse individual segments.
The total weight using any edge is still bounded by \(|i_e|\), because each original path contributes at most once there.
For positive \(h_B(\mu_n)\) normalize these segments to a probability law and apply \eqref{eq:local}.
Multiplying back by \(h_B(\mu_n)^2\) gives
\[
 c_\delta q_r m^{-\delta(4+\beta+\delta)} h_B(\mu_n)^2
 \le \sum_{e\subset B(z_B,8r)} |i_e|^2 ,
\]
also true for zero mass.
Sum over \(B\) and use bounded overlap and \(\sum_e |i_e|^2=S_n\).
This gives
\[
 Q_m(\mu_n)\le C_\delta m^{\delta(4+\beta+\delta)} S_n/q_r .
\]
Since \(n/r\) is comparable to \(m\), \eqref{eq:ratio} yields \eqref{eq:upper}.
\end{proof}

\section{Lifting an arbitrary law to a flow}\label{sec:lift}

The reverse bound must hold for a law chosen with complete knowledge of the configuration.
In particular we cannot assume that an arbitrary visit to a box has a typical entrance or exit.
We will bound the number of distinct local components that can occur along crossings, then charge for each of them at most once per path.

\begin{lemma}\label{lem:lift}
With conditional probability at least \(1-C_\delta m^{-4}\), simultaneously for all \(\mu\in\mathcal P(\mathcal C_n)\),
\begin{equation}\label{eq:lower}
 Q_m(\mu)\ge c_\delta T_n m^{\beta-3\delta}.
\end{equation}
\end{lemma}

\begin{proof}
For each \(B\), consider the open components of the induced square \(B(z_B,3r)\) meeting \(B(z_B,r)\) and reaching the boundary of \(B(z_B,3r)\).
We need two properties simultaneously over the grid.

First, there are at most \(J_m=\lceil C\log m\rceil\) such components in each square.
They give vertex-disjoint traversals of the annulus with radii \(r,3r\).
Choose \(C>7/\log(1/\rho)\) in the corresponding BK estimate and sum over \(m^2\) boxes.

Second, any two distinct sites in the same such component admit a unit flow between them in \(B(z_B,6r)\) of energy at most \(C_\delta m^\delta q_r\).
Indeed, their connecting path in \(B(z_B,3r)\) has margin at least \(3r\) from the boundary of the larger square, a fixed positive fraction of its side.
Use the interior hypothesis from Section~\ref{sec:inputs} on the square of \(12r+1\) sites per side with \(t=m^\delta\) and \(A>7/\delta\).
Apply \eqref{eq:ratio} to compare \(q_{12r+1}\) with \(q_r\).
The union bound over squares costs only \(m^2\), since the hypothesis already controls all the interior paths.
In particular this argument also works for boxes touching a side of \(I\).
The flow may use the extended configuration outside \(\Lambda_n\).
Together the two failure probabilities after conditioning are at most \(C_\delta m^{-4}\).

Assign each vertex of \(\Lambda_n\) to one closed grid square containing its rescaled position, resolving ties deterministically.
The assigned vertex lies in \(B(z_B,r)\) since its distance from the chosen center is at most \(N/(2m)+1/2\).
Along a simple crossing \(\gamma\), give each vertex the label \((B,C)\), with \(C\) its open component in \(B(z_B,3r)\).
Following \(\gamma\) towards an endpoint outside that square shows that \(C\) reaches the boundary.
Thus at most \(J_m\) labels occur for a given \(B\).

The reason to retain \(C\) is the same as in DMMY's construction of a shortest string of good boxes.
There a repeated box must be visited in different local components, since a connection inside the region would shorten the string
\cite[proof of Lemma~6.1, Step~2a after (6.7), p.~70]{DMMY}.
See also their proof of Lemma~6.7 before (6.29) and Step~4 on p.~104.
Here we erase loops of labels separately for each given crossing and control the energy after averaging the resulting flows.

Whenever a label repeats, delete the part after its first occurrence through the repeated occurrence.
The new transition out of the retained label, if any, uses the actual edge out of the later occurrence.
Continue until all labels are distinct.
This preserves the first and last labels and leaves an original crossing edge realizing each surviving transition.
For a surviving label join the endpoint of its incoming edge to the starting point of its outgoing edge by the flow from the second property.
Both belong to the recorded component, even if the visits were far apart along \(\gamma\).
At the first and last labels use the original start and end of \(\gamma\) as the missing endpoints.
Use the zero vector for coinciding endpoints.
Add a unit along each transition edge.
The divergences telescope, yielding a unit flow between the actual endpoints of \(\gamma\) in \(\widehat\Lambda_n\).

Charge a transition edge to its departing label.
The vector for each label is supported in \(B(z_B,6r)\), including the transition since it leaves from within \(B(z_B,r)\).
Its norm is at most \(C_\delta(m^\delta q_r)^{1/2}\) by the triangle inequality and \(q_r\ge1\) for large \(r\).
Choose a crossing representing each trace and average the constructed flows under \(\mu\).
If \(v_B\) denotes the averaged vector charged to box \(B\), then
\[
 \|v_B\|_2\le C_\delta J_m(m^\delta q_r)^{1/2} h_B(\mu).
\]
Indeed a trace can incur a charge in \(B\) only if it hits \(B\), and has at most \(J_m\) surviving labels there.
All choices for a fixed finite configuration can be made in deterministic order.

The sum of the vectors is a unit flow between the original columns in \(\widehat\Lambda_n\).
Any extra visits to the columns preserve the total flux after wiring.
By Thomson's principle, Cauchy--Schwarz on each edge and bounded overlap,
\[
 q_n T_n\le \Big\|\sum_B v_B\Big\|_2^2
 \le 40^2\sum_B\|v_B\|_2^2
 \le C_\delta J_m^2 m^\delta q_r Q_m(\mu).
\]
Finally \(q_n/q_r\ge c_\delta m^{\beta-\delta}\) by \eqref{eq:ratio}, and \(J_m^2\le C_\delta m^\delta\).
These estimates give \eqref{eq:lower} for every law on the same event.
\end{proof}

\section{One law on the limiting family}\label{sec:limit}

A closed square can gain a hit in the limit of a sequence of traces that miss it.
We first make the comparison continuous.
For each fixed \(m\) set
\[
 f_B(K)=\max\{0,1-m\operatorname{dist}_\infty(K,B)\},
 \qquad F_m(\mu)=\sum_{B\in\mathcal G_m}
                   \left(\int f_B\,d\mu\right)^2 .
\]
Each \(f_B\) is continuous on \(\mathcal K(I)\), so \(F_m\) is continuous under weak convergence of measures there.
Also
\begin{equation}\label{eq:smooth}
 Q_m(\mu)\le F_m(\mu)\le81 Q_m(\mu).
\end{equation}
Positive \(f_B\) requires a hit of \(B\) or one of its at most eight neighbors.
Squaring the sum of their hit probabilities costs a factor of nine by Cauchy--Schwarz, and summing over \(B\) costs another nine.

The function
\[
 \mathcal A\longmapsto
 \min_{\mu\in\mathcal P(\mathcal A)} F_m(\mu)
\]
is continuous for Hausdorff convergence of families.
Indeed the support condition \(\mu(\mathcal A)=1\) is closed under joint convergence.
All approximating families eventually lie in every fixed closed neighborhood of the limit, so the limiting law gives each such neighborhood full mass.
Compactness of probability measures on \(\mathcal K(I)\) now gives the lower limit inequality by passing to a convergent subsequence of minimizers.
For the upper limit inequality approximate a minimizer on the limit family by a finite atomic law there, then move each atom to a nearby member of the approximating family.
For comparison, \(W_m\) itself is Borel.
For each hit vector, the set of traces realizing it is an intersection of a closed set and an open set, hence a countable union of closed sets.
Whether a compact family meets this set is a Borel test, and there are only finitely many vectors.

Start with the subsequence of conditioned family laws giving the prescribed limit.
Along a further subsequence take joint weak convergence
\[
 (\mathcal C_n,\mu_n,U_n,T_n)
 \ \Longrightarrow\ (\mathcal C,\mu_*,U,T).
\]
This is possible by compactness of the first two state spaces, upper tightness of \(U_n\) and \(0<T_n\le U_n\).
Lemma~\ref{lem:cuts} guarantees \(T>0\) almost surely, and \(U\) is finite.
The closed support condition gives \(\mu_*(\mathcal C)=1\).
This subsequence is chosen before any limits in \(m\) or \(\delta\).

By Lemmas~\ref{lem:projection} and~\ref{lem:lift} and \eqref{eq:smooth}, for each fixed sufficiently large \(m\) we have
\begin{equation}\label{eq:limit}
 c_\delta T m^{\beta-3\delta}
 \le \min_{\mu\in\mathcal P(\mathcal C)} F_m(\mu)
 \le F_m(\mu_*)\le C_\delta U m^{\beta+\delta(5+\beta+\delta)}
\end{equation}
with probability at least \(1-C_\delta m^{-4}\).
Indeed these inequalities describe a closed event in the joint variables.
Its limiting probability is at least the upper limit of the approximating probabilities.
The constant on the right absorbs the factor \(81\).

By Borel--Cantelli, \eqref{eq:limit} holds eventually over all integer \(m\), almost surely for each member of a countable sequence \(\delta\downarrow0\).
Use \eqref{eq:smooth} on both sides, then take logarithms and divide by \(\log m\).
This proves \eqref{eq:main} under the joint limit law.
Disintegrating this law over \(\mathcal C\) gives existence of a suitable \(\mu_*\) for almost every realized family.
All the events used here are Borel on standard Borel spaces.
This construction leaves open whether a limiting law of the electrical paths is unique.

\section{Overlap given the first trace}\label{sec:pointwise}

Fix a family satisfying \eqref{eq:main} whose traces are connected and meet the two vertical sides.
Write \(W_m=W_m(\mathcal C)\).
The rest of the proof of Theorem~\ref{thm:main} is deterministic in this family.

For a fixed \(\mu\), a small value of \(H_m(K,\mu)\) is unlikely at any particular resolution.
Indeed if \(E=\{K:H_m(K,\mu)<t\}\) has mass \(a>0\), apply the definition of \(W_m\) to \(\mu(\,\cdot\mid E)\) to obtain
\[
 a^2 W_m\le
 \sum_B \mu(E\cap\{K:K\cap B\ne\varnothing\})^2
 \le \int_E H_m(K,\mu)\,d\mu(K)\le at .
\]
With \(t=m^{\beta-\varepsilon}\), \(\varepsilon>0\), the resulting bound on \(a\) is summable over dyadic \(m\).
For intermediate resolutions one difficulty remains.
Two traces hitting the same coarse square may hit disjoint fine squares, and grid lines at successive integer resolutions need not align.
We must control the resolution at which each trace does worst.

\subsection*{An upper bound across comparable grids}

For \(d\le m\le2d\), let \(B'\sim B\) for \(d\)-grid squares whose indices differ by at most two in each coordinate, including \(B'=B\).
Then
\begin{equation}\label{eq:pointupper}
 H_m(K,\mu)\le
 16\sum_{\substack{B\in\mathcal G_d\\ K\cap B\ne\varnothing}}
        \ \sum_{B'\sim B} h_{B'}(\mu).
\end{equation}
For each hit \(m\)-square choose a point of \(K\) in it and assign the square to a \(d\)-square containing that point.
At most \(4^2\) squares can be assigned to one \(B\), allowing for closed endpoints.
Every point of an assigned square belongs to the indicated neighborhood.
Integrating the right side gives at most \(400 Q_d(\mu)\) by \(2xy\le x^2+y^2\) and the bound of \(25\) neighbors.
For \(\mu_*\), Markov's inequality at \(d^{\beta+\varepsilon}\) therefore controls all \(m\in[d,2d]\) at once with failure probability at most
\(400d^{-\varepsilon+o(1)}\), summable over dyadic \(d\).

\subsection*{A lower bound with resolution chosen by the trace}

Pilgrim and Thurston \cite[Lemma~5.5]{PT} compare moduli for two fixed covers of bounded overlap.
For the lower pointwise estimate we need a comparison where the first trace can choose the cover used to measure both traces.

\begin{lemma}\label{lem:grid}
Let \(d\ge1\) be an integer and let \(m(K)\) be any Borel choice of an integer in \([d,2d]\) for each \(K\in\mathcal C\).
For every \(\nu\in\mathcal P(\mathcal C)\), with \(\ell=64d\),
\begin{equation}\label{eq:grid}
 Q_\ell(\nu)\le 17^4\cdot8\cdot66^2
       \int H_{m(K)}(K,\nu)\,d\nu(K).
\end{equation}
\end{lemma}

\begin{proof}
For a fixed \(K\), call a hit of an \(\ell\)-square \(B\) good if some \(p\in K\cap B\) has at least one coordinate at distance at least \(2/\ell\) from the grid lines in that coordinate of the \(m(K)\)-grid.
Its coarse squares have width between \(32/\ell\) and \(64/\ell\).

Every hit is within index distance eight in each direction of a good hit.
Indeed, for a hit that is not good take any \(p\in K\cap B\).
Both coordinates lie within \(2/\ell\) of coarse grid lines, so \(\|p-v\|_\infty\le2/\ell\) for some coarse grid vertex \(v\).
At least one of the two vertical sides is at distance at least \(1/2\) from \(v\), and \(K\) reaches that side.
Connectedness gives a point of \(K\) at distance exactly \(4/\ell\) from \(v\) in the maximum norm.
In a coordinate attaining this distance the next coarse line is at least \(28/\ell\) away.
This point gives a good hit and is at most \(6/\ell\) from \(p\), sufficient for the claimed index bound even with boundary ties.
Write \(g_B\) for the \(\nu\)-probability of a good hit.
Each ordinary hit probability is bounded by the sum of \(g_{B'}\) over this neighborhood.
Cauchy--Schwarz and the multiplicity bound \(17^2\) give
\[
 Q_\ell(\nu)\le 17^4\sum_B g_B^2 .
\]

For each good hit choose a coarse square \(C(K,B)\) and one of four types.
A type specifies a coordinate with the two-sided margin \(2/\ell\), and a sign in the other coordinate.
We require a witness \(p\in K\cap B\cap C(K,B)\) with that margin and with at least \(1/\ell\) of room inside \(C(K,B)\) from \(p\) in the signed direction.
Such a sign exists by the width bound.
Use the first feasible pair of square and type in a fixed order.
For fixed resolution, square and type, feasibility is intersection of \(K\) with a fixed compact set given by the closed constraints.
Thus these choices are Borel on the finitely many strata of \(m(K)\), with no need to select witness points measurably.

Suppose two traces \(K,K'\) have good hits of the same type in \(B\).
Take any corresponding witnesses and order them along the signed coordinate.
The later point lies in the earlier point's coarse square.
Indeed the two points are at most \(1/\ell\) apart in each coordinate, and the earlier square has the required margins.
Thus at least one trace meets the other's chosen square, even when the two coarse grids differ.

Write \(g_{B,j}\) for the probability of a good hit of type \(j\).
By Cauchy--Schwarz and then exchangeability of two independent \(\nu\)-samples,
\begin{align*}
 \sum_B g_B^2
 &\le4\sum_{B,j}g_{B,j}^2\\
 &\le8\int \sum_{B\ \mathrm{good\ for}\ K}
       \nu\{K':K'\cap C(K,B)\ne\varnothing\}\,d\nu(K).
\end{align*}
The factor two in the second step allows either direction of the hit.
For fixed \(K\), a coarse square \(C(K,B)\) meets \(K\) and can occur at most \(66^2\) times, since it meets at most that many closed \(\ell\)-squares.
This proves \eqref{eq:grid}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
For arbitrary \(\mu\) choose the least integer \(m(K)\) minimizing \(H_m(K,\mu)\) over \(d\le m\le2d\).
This choice is Borel by the closed hit tests.
Let
\[
 E=\{K:H_{m(K)}(K,\mu)<t\},\qquad a=\mu(E).
\]
If \(a>0\) set \(\nu=\mu(\,\cdot\mid E)\).
Each hit probability under \(\nu\) is at most \(1/a\) times its value under \(\mu\), so \(H_{m(K)}(K,\nu)\le t/a\) on \(E\).
Lemma~\ref{lem:grid} and \(W_{64d}\le Q_{64d}(\nu)\) give
\[
 a\le 17^4\cdot8\cdot66^2\, t/W_{64d}.
\]
For dyadic \(d\) take \(t=d^{\beta-\varepsilon}\).
By \eqref{eq:main} the bound is summable, since it is \(d^{-\varepsilon+o(1)}\).
Borel--Cantelli, \(\log m/\log d\to1\) uniformly on \([d,2d]\), and a countable sequence \(\varepsilon\downarrow0\) give \eqref{eq:pointwise}.
The bound \eqref{eq:pointupper} gives the matching upper limit for \(\mu_*\) by the same argument.
The family was fixed before choosing \(\mu\), so no intersection of uncountably many probability-one events for \(\mathcal C\) is involved.

Finally, for two independent \(\mu_*\)-samples the expected count of common \(m\)-squares equals \(Q_m(\mu_*)\).
By Markov's inequality and Borel--Cantelli the count is eventually at most \(m^{\beta+\varepsilon}\) along dyadic \(m\), almost surely.
These squares cover the intersection.
Dyadic scales suffice for upper box dimension, by monotonicity of covering numbers between consecutive dyadic scales.
Taking a countable sequence of positive \(\varepsilon\) tending to zero proves the assertion.
\end{proof}

\section{Weighted passage and the spectral question}\label{sec:dual}

For a compact family of crossing traces put
\[
 L_m(\mathcal C)=
 \max_{\substack{w_B\ge0\\ \sum_B w_B^2\le1}}
 \ \min_{K\in\mathcal C}
 \sum_{B\in\mathcal G_m:\, B\cap K\ne\varnothing}w_B .
\]
This is the largest weight that one can force every crossing to collect with a unit \(\ell^2\) budget.
At a fixed resolution the identity
\begin{equation}\label{eq:dual}
 L_m(\mathcal C)^2=W_m(\mathcal C)
\end{equation}
is the expected overlap formula of Albin and Poggi-Corradini \cite[Theorem~5.1]{AP}.
Here the objects are distinct hit vectors, each square is a resource of unit cost, and \(L_m^2\) is the reciprocal of combinatorial \(2\)-modulus by rescaling \cite[Section~5.1, (5.1)]{PT}.

For completeness, let \(h\) be the point nearest the origin in the convex hull of the hit vectors.
Every convex combination is realized by a law, taking a representative trace for each vector.
All vectors have nonnegative coordinates and coordinate sum at least one, so \(h\ne0\).
For every hit vector \(g\), differentiate the squared norm along the segment from \(h\) to \(g\) at \(h\) to get \(h\cdot g\ge\|h\|_2^2\).
Thus \(w=h/\|h\|_2\) guarantees weight \(\|h\|_2\).
Conversely, for every admissible \(w\), the minimum over \(g\) is at most \(w\cdot h\le\|h\|_2\).
This proves \eqref{eq:dual} and attainment of the maximum.

\begin{corollary}\label{cor:test}
Under the hypotheses of Section~\ref{sec:inputs}, almost surely for any limit law in Theorem~\ref{thm:main},
\begin{align*}
 \beta&=2\lim_{m\to\infty}\frac{\log L_m(\mathcal C)}{\log m}\\
 &=\inf\left\{s\in\mathbb R:
  \text{some }\mu\in\mathcal P(\mathcal C)
  \text{ satisfies }\sum_{k\ge1}2^{-ks}Q_{2^k}(\mu)<\infty\right\}.
\end{align*}
Assume in addition the return probability estimate of \cite[Corollary~1.4]{DMMY}.
Then \(d_s<4/3\) for the triangular incipient infinite cluster if and only if, for some such limit law and some \(\varepsilon>0\), with positive probability
\begin{equation}\label{eq:target}
 L_m(\mathcal C)\ge m^{91/192+\varepsilon}
 \qquad\text{for infinitely many integers \(m\)}.
\end{equation}
If this holds, it holds almost surely for every such limit law with a sufficiently small fixed \(\varepsilon>0\).
\end{corollary}

\begin{proof}
The first equality follows from \eqref{eq:main} and \eqref{eq:dual}.
For \(s>\beta\) use \(\mu_*\) in the series.
For \(s<\beta\) the lower bound \(Q_{2^k}(\mu)\ge W_{2^k}(\mathcal C)\) forces divergence for every \(\mu\).

For the spectral assertion, the incipient infinite cluster is obtained by conditioning the origin to connect to distance \(R\) and letting \(R\to\infty\).
Write \(p_{2t}(0,0)\) for the return probability at time \(2t\) of discrete-time simple random walk from the origin on the realized cluster.
With \(D=91/48\) the additional hypothesis gives almost surely
\[
 p_{2t}(0,0)=t^{-D/(D+\beta)+o(1)},\qquad
 d_s=-2\lim_{t\to\infty}\frac{\log p_{2t}(0,0)}{\log t}
     =\frac{2D}{D+\beta}.
\]
Thus \(d_s<4/3\) exactly when \(\beta>D/2=91/96\).
On the full-probability event of the first equality, \eqref{eq:target} forces \(\beta/2\ge91/192+\varepsilon\).
A positive probability of \eqref{eq:target} therefore suffices, since \(\beta\) is deterministic.
Conversely if \(\beta>91/96\), choose \(0<\varepsilon<\beta/2-91/192\).
Then \eqref{eq:target} holds eventually almost surely for each limit law.
\end{proof}

To see the precision required, suppose \(k\) squares are compulsory for all crossings.
Putting weight \(k^{-1/2}\) on each gives \(L_m^2\ge k\) for \(k>0\).
A count with exponent \(3/4\) alone would leave a gap of \(19/96\) to the target for \(\beta\).
More generally, if every trace hits at least \(m^{u+o(1)}\) squares and all hits lie in a common collection of at most \(m^{b+o(1)}\) squares, Cauchy--Schwarz gives \(Q_m(\mu)\ge m^{2u-b+o(1)}\).
Using this alone would require \(2u-b>91/96\).
The comparison proved here supplies neither that estimate nor weights satisfying \eqref{eq:target}.
The comparison of \(d_s\) with \(4/3\) and the exact values of \(d_s\) and \(\beta\) remain unresolved.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}